\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{plum}{HTML}{633B85}
\definecolor{wine}{HTML}{78283A}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=pine,
  urlcolor=wine,
  pdftitle={Exact 1-Copy Steering, Bilateral 2-Extendibility, and Linear-Shrinking Geometry of Bound-Entangled Two-Qutrit States},
  pdfauthor={Samuil Petkov},
  pdfsubject={Quantum Information Theory; Bound Entanglement; EPR Steering; 2-Extendibility; Unextendible Product Bases},
  pdfkeywords={bound entanglement, positive partial transpose, EPR steering, symmetric 2-extendibility, local hidden-state models, unextendible product bases, Lean 4}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\id}{I}
\newcommand{\T}{\mathsf{T}}
\newcommand{\tp}{\otimes}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}

\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\code}[1]{{\small\ttfamily #1}}

\title{\bfseries\Large Exact 1-Copy Steering, Bilateral 2-Extendibility, and\\
Linear-Shrinking Geometry of Bound-Entangled Two-Qutrit States}
\author{Samuil Petkov\\[2pt]
\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{\small 21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study how many measurement settings are needed to reveal steering in a pair of three-level quantum systems. In a steering test, Alice tries to prepare ensembles on Bob's side that cannot be explained by a pre-existing distribution of local quantum states. For a family obtained by adding white noise to a bound-entangled state, we compare tests with two and six settings. For white-noise fractions from $10^{-5}$ up to but excluding $0.000088231883$, any two settings admit a hidden-state explanation, yet six settings rule it out. The result holds in both directions.

The proof combines a linear steering inequality with explicit symmetric extensions of the noisy state. We also construct extensions for a continuous family of unfiltered states and examine how the rank and reality of measurement effects constrain a geometric test for steering. The six-setting violation leaves open whether the same states admit a classical model for all single-copy Bell experiments.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 81P40. Secondary 81P45, 81P15, 15B48.\par
\noindent\textit{Keywords.} Bound entanglement, positive partial transpose, Einstein--Podolsky--Rosen steering, symmetric 2-extendibility, unextendible product bases, local hidden-state models.\par}

\section{Steering with two and six settings}
\label{sec:intro}

Alice and Bob share a quantum state. Alice chooses a measurement and reports her outcome. Bob can then sort his systems according to her report and determine the state of each group. Could he have received a quantum state drawn from a fixed distribution, with Alice merely telling him how to sort his records? If no such description works, Alice can \emph{steer} Bob's state~\cite{WJD2007,Uola2020}. The answer can depend on how many measurements Alice is allowed to choose from.

We consider a density operator $\rho$ on $\C^{d_A}\tp\C^{d_B}$. It is separable if it is a convex combination of product states and entangled otherwise. Transposing the matrix indices on Bob's side gives the partial transpose $\rho^{T_B}$. Every separable state satisfies $\rho^{T_B}\succeq0$~\cite{Peres1996}. The converse can fail. A state with positive partial transpose (PPT) has zero distillable entanglement, $E_D(\rho)=0$, under local operations and classical communication~\cite{Horodecki1997,HHH1998}. An entangled state with this property is called bound entangled.

A measurement $M$ with finitely many outcomes is a collection of positive operators $M_a$ summing to the identity, also called a positive operator-valued measure (POVM). Bob's unnormalized conditional state is $\sigma_{a|M}=\Tr_A[(M_a\tp\id)\rho]$. Its trace is the probability of Alice's outcome $a$. The family of these matrices is called an \emph{assemblage}. A local hidden-state (LHS) model reproduces it from a fixed ensemble on Bob's side and a classical response rule for Alice.

A Bell experiment imposes a weaker requirement on the model. Both observers need only reproduce probabilities $P(a,b|M,N)=\Tr[\rho(M_a\tp N_b)]$ using local response rules and shared randomness. Every LHS model gives such a local hidden-variable (LHV) model. The reverse implication fails even for general measurements~\cite{Quintino2015}. In particular, proving steering does not suffice to establish Bell nonlocality. Examples of PPT states exhibiting steering~\cite{Moroder2014} and Bell nonlocality~\cite{VB2014,YuOh2017,PV2017} are known.

One can also let the observers measure several copies together. Some states that are local on one copy violate a Bell inequality on several copies~\cite{Palazuelos2012,CABV2013}. Recent constructions use several copies of a two-qutrit PPT state to win a game with certainty that no classical strategy can win~\cite{Huff2026,Petkov2026L1}. The unresolved question is whether a bound-entangled state can be local for all single-copy POVMs yet violate a Bell inequality on finitely many copies without communication, filtering or postselection.

We study the single-copy side of this question. Our examples come from an \emph{unextendible product basis} (UPB), an orthogonal family of product vectors whose orthogonal complement contains no product vector~\cite{Tiles1999,DiVincenzo2003}. These include Tiles, Pyramid, $\mathrm{UPB}_{14/11}$ and the locally filtered state $S_{\mathrm{ico}}$ of~\cite{Petkov2026L1}. A symmetric extension to two copies of one party is a state on three systems with the given pair as both corresponding marginals. We call the state bilaterally 2-extendible if such an extension exists separately on either side~\cite{TDS2003,DPS2004}. This gives a way to compare what two and six settings can detect.

\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item A steering witness is a quantity whose value is bounded for every LHS model. We construct a linear witness from six product vectors in the kernel of the state (Theorems~\ref{thm:lhs_bound}--\ref{thm:linear_ineq}). Both $S_{\mathrm{ico}}$ and its skew-filtered companion violate the inequality in both directions (Theorem~\ref{thm:ico_steer}). For $S_{\mathrm{ico}}$ we also rule out a symmetric extension on either side, even at white-noise fraction $7\times10^{-10}$ (Theorem~\ref{thm:nonext}).
  \item Now mix in white noise and write $\rho_\epsilon=(1-\epsilon)S_{\mathrm{ico}}+\epsilon\id_9/9$. At $\epsilon=10^{-5}$ we can construct symmetric extensions on both sides. Mixing in more white noise preserves them. Yet the six-setting witness still detects steering in both directions throughout $10^{-5}\le\epsilon<8.8231883\times10^{-5}$ (Theorem~\ref{thm:noisy_window}).
  \item One approach to constructing a hidden-state model replaces a continuum of measurements by a finite list and adds a controlled amount of noise~\cite{Hirsch2016,Cavalcanti2016}. We examine the restriction to real rank-one effects, and show what changes when either restriction is lifted (Theorems~\ref{thm:real_nogo} and~\ref{thm:face_loophole}).
  \item For the unfiltered family $\rho_{\mathrm{UPB}}(t)$, $t>0$, and for Tiles, we construct symmetric extensions on both sides (Theorem~\ref{thm:upb_family}). In particular the unfiltered state at $t=14/11$ admits extensions that its filtered version lacks.
\end{enumerate}

The interval in the second result illustrates the distinction. An extension permits two measurement choices to be represented on separate systems. With six choices the extension no longer supplies such a representation. The steering inequality shows that, for these states, no other local hidden-state representation can replace it.

\section{A steering inequality from product vectors}
\label{sec:lhs}

A product vector in the kernel specifies a joint event that never occurs. In a hidden-state model this zero cannot arise from cancellation, since each contribution is nonnegative. It therefore restricts the individual states in the ensemble. The point of using several such vectors is that a nonzero vector in three dimensions cannot be perpendicular to three linearly independent directions. We first make this counting argument precise, then replace the exact zeros by a penalty so that the test also applies to noisy data.

For any nonzero vector $z \in \C^3$, denote its normalized rank-$1$ projector by
\begin{equation}\label{eq:proj_norm}
  P_z := \frac{z z^\dagger}{z^\dagger z}.
\end{equation}
Given a bipartite state $\rho$ on $\C^3 \tp \C^3$ with Bob reduced state $\rho_B := \Tr_A(\rho)$, a measure-theoretic $1$-copy LHS model from Alice to Bob on a measurable space $(\Omega, \mu)$ consists of an integrable positive-semidefinite operator-valued map $\omega \mapsto \tau_\omega \succeq 0$ obeying $\int_\Omega \tau_\omega\,d\mu(\omega) = \rho_B$ and measurable response probabilities $p(a|M,\omega) \in [0, 1]$ ($\sum_a p(a|M,\omega) = 1$) reproducing every steered Bob state $\sigma_{a|M} := \Tr_A[(M_a \tp \id_3)\rho] = \int_\Omega p(a|M,\omega)\tau_\omega\,d\mu(\omega)$.

\begin{theorem}[Universal Finite-Ray LHS Operator Bound]\label{thm:lhs_bound}
Let $\rho$ be a state on $\C^3\tp\C^3$ possessing $K \ge 2$ product kernel rays $\{\ket{u_j}\tp\ket{v_j}\}_{j=0}^{K-1} \subset \ker(\rho)$ ($u_j, v_j \neq 0$) such that $\{v_j\}_{j=0}^{K-1}$ is in general position ($\det[v_i, v_j, v_k] \neq 0$ for all pairwise distinct $i,j,k$). Set $\Sigma_j := \Tr_A[(P_{u_j}\tp \id_3)\rho]$. Then every measure-theoretic $1$-copy LHS model obeys:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{(Unweighted operator bound)} $\sum_{j=0}^{K-1} \Sigma_j \preceq 2\rho_B$.
  \item \emph{(Weighted bound as an analytic corollary)} For any nonnegative weights $w_0,\dots,w_{K-1} \ge 0$,
    \[
      \sum_{j=0}^{K-1} w_j \Sigma_j \preceq \Bigl(\max_{i \neq j}(w_i + w_j)\Bigr)\,\rho_B.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
For each $j \in \{0,\dots,K-1\}$, $\bra{v_j}\Sigma_j\ket{v_j} = \bra{u_j,v_j}\rho\ket{u_j,v_j}/\norm{u_j}^2 = 0$. Setting $p_j(\omega) := p(0|\{P_{u_j}, \id_3 - P_{u_j}\}, \omega) \in [0,1]$, the LHS decomposition yields $\int_\Omega p_j(\omega)\bra{v_j}\tau_\omega\ket{v_j}\,d\mu(\omega) = 0$. Because each integrand is nonnegative $\mu$-a.e., $p_j(\omega)\bra{v_j}\tau_\omega\ket{v_j} = 0$ holds $\mu$-a.e.\ simultaneously for all $j$ (a finite union of null sets).

Fix $\omega$ outside that null set and any test vector $\psi \in \C^3$. If $\tau_\omega = 0$, then $(\sum_j p_j(\omega))\bra{\psi}\tau_\omega\ket{\psi} = 0 \le 2\bra{\psi}\tau_\omega\ket{\psi}$ holds identically without dividing by $\Tr(\tau_\omega)$. If $\tau_\omega \neq 0$, then $\tau_\omega \succeq 0$ and $\bra{v_j}\tau_\omega\ket{v_j} = 0$ force $\tau_\omega v_j = 0$; since any three distinct $v_j$ span $\C^3$, at most two indices $j$ can satisfy $p_j(\omega) \neq 0$. Thus $\sum_j p_j(\omega) \le 2$ and $(\sum_j p_j(\omega))\bra{\psi}\tau_\omega\ket{\psi} \le 2\bra{\psi}\tau_\omega\ket{\psi}$. Integrating over $\Omega$ establishes~(a).

For~(b), choose distinct indices $i_1, i_2$ with $w_{i_1} \ge w_{i_2} \ge w_j \ge 0$ for all $j \notin \{i_1, i_2\}$. Using $0 \preceq \Sigma_j \preceq \rho_B$ and~(a),
\[
  \sum_{j=0}^{K-1} w_j \Sigma_j
  \preceq w_{i_1}\Sigma_{i_1} + w_{i_2}\sum_{j \neq i_1}\Sigma_j
  = (w_{i_1} - w_{i_2})\Sigma_{i_1} + w_{i_2}\sum_{j=0}^{K-1}\Sigma_j
  \preceq (w_{i_1} + w_{i_2})\rho_B,
\]
so nonuniform weights cannot detect a violation missed by the unweighted bound~(a).
\end{proof}

Because exact kernel equations $\bra{v_j}\Sigma_j\ket{v_j} = 0$ are broken by any nonzero isotropic white noise, turning Theorem~\ref{thm:lhs_bound} into a noise-robust steering witness requires replacing the hard kernel constraint with a finite linear penalty.

\begin{theorem}[Finite-$\Lambda$ Deterministic-Subset Steering Inequality and White-Noise Threshold]\label{thm:linear_ineq}
Under the hypotheses of Theorem~\ref{thm:lhs_bound} with $K = 6$, fix a nonzero witness vector $\psi \in \C^3$ and define $V_S := \sum_{j \in S} P_{v_j}$ for $S \subseteq \{0,\dots,5\}$. Set
\begin{equation}\label{eq:lambda_min}
  \Lambda_{\min}(\psi, \{v_j\}) := \max_{\substack{S \subseteq \{0,\dots,5\}\\ \abs{S} \ge 3}}
    (\abs{S} - 2)\,\frac{\psi^\dagger V_S^{-1} \psi}{\psi^\dagger \psi} < \infty.
\end{equation}
Then for every penalty $\Lambda \ge \Lambda_{\min}$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item Every measure-theoretic $1$-copy LHS assemblage $\{\sigma_{0|j}, \sigma_{1|j}\}_{j=0}^5$ obeys
    \begin{equation}\label{eq:W6ray}
      W_{\mathrm{6ray}} := \sum_{j=0}^5 \Tr(P_\psi \sigma_{0|j}) - 2\Tr(P_\psi \rho_B)
        - \Lambda \sum_{j=0}^5 \Tr(P_{v_j} \sigma_{0|j}) \le 0.
    \end{equation}
  \item On the maximally mixed state $\id_9/9$, $W_{\mathrm{6ray}}(\id_9/9) = -\frac{2}{3}\Lambda$. Hence for isotropic white noise $\rho_\epsilon := (1-\epsilon)\rho + \epsilon\,\id_9/9$,
    \begin{equation}\label{eq:white_noise}
      W_{\mathrm{6ray}}(\rho_\epsilon) = (1-\epsilon)W_{\mathrm{6ray}}(\rho) - \frac{2}{3}\Lambda\epsilon > 0
      \iff \epsilon < \epsilon_{\max}(\Lambda) := \frac{W_{\mathrm{6ray}}(\rho)}{W_{\mathrm{6ray}}(\rho) + \frac{2}{3}\Lambda}.
    \end{equation}
  \item Every finite separable state satisfies $W_{\mathrm{6ray}} \le 0$; hence $W_{\mathrm{6ray}}(\rho) > 0$ certifies that $\rho$ is entangled (and bound-entangled whenever $\rho^{T_B} \succeq 0$).
\end{enumerate}
\end{theorem}

\begin{proof}
For any hidden operator $\tau_\omega \succeq 0$ and stochastic vector $p(\omega) \in [0,1]^6$, the pointwise integrand is affine in $p(\omega)$ and therefore maximized at one of the $2^6 = 64$ deterministic vertices $a \in \{0,1\}^6$ with support $S = \{j : a_j = 1\}$, yielding $\Tr(H_S \tau_\omega)$ where $H_S = (\abs{S} - 2)P_\psi - \Lambda V_S$. For $\abs{S} \le 2$, $-H_S \succeq 0$ trivially. For $\abs{S} \ge 3$, general position ensures $V_S \succ 0$; by the Schur-complement / Cauchy--Schwarz inequality,
\[
  (\abs{S} - 2)\frac{\abs{\braket{\psi}{x}}^2}{\norm{\psi}^2} \le \Lambda \bra{x}V_S\ket{x} \quad \forall x \in \C^3
  \iff \Lambda \ge (\abs{S} - 2)\frac{\psi^\dagger V_S^{-1}\psi}{\psi^\dagger \psi}.
\]
Applying this single-vector bound to the columns of $\tau_\omega^{1/2}$ yields $\Tr(H_S \tau_\omega) \le 0$ for all $\tau_\omega \succeq 0$. Integrating over $\Omega$ proves~(a). For~(b), on $\id_9/9$ we have $\rho_B = \id_3/3$ and $\sigma_{0|j} = \id_3/9$, so $\sum_{j=0}^5 \Tr(P_\psi \sigma_{0|j}) - 2\Tr(P_\psi \rho_B) = \frac{6}{9} - \frac{2}{3} = 0$ and $\sum_{j=0}^5 \Tr(P_{v_j}\sigma_{0|j}) = \frac{6}{9} = \frac{2}{3}$. Part~(c) follows by treating any finite convex combination $\sum_t q_t \sigma_t \tp \tau_t$ as a finite LHS model with $p_j(t) = \Tr(P_{u_j}\sigma_t) \in [0,1]$.
\end{proof}

\section{How white noise changes steering and symmetric extensions}
\label{sec:ico}

Let $\mathrm{UPB}_{14/11}$ denote the rational rank-$4$ $5$-cycle UPB state $\rho_{\mathrm{UPB}}(14/11)$ defined in Section~\ref{sec:upb}, and consider the rational local filter $G_{120} := (R_{120}^{-1})^\T$ built from
\[
  R_{120} = \begin{pmatrix} 120 & -54 & 26 \\ 0 & -107 & -42 \\ 0 & 0 & 130 \end{pmatrix},
  \qquad
  G_{120} = \begin{pmatrix} \frac{1}{120} & 0 & 0 \\[4pt] -\frac{9}{2140} & -\frac{1}{107} & 0 \\[4pt]
    -\frac{101}{33384} & -\frac{21}{6955} & \frac{1}{130} \end{pmatrix}.
\]
The normalized state
\[
  S_{\mathrm{ico}} := \frac{(G_{120}\tp G_{120})\,\rho_{\mathrm{UPB}}(14/11)\,(G_{120}\tp G_{120})^\T}{\Tr\bigl[(G_{120}\tp G_{120})\,\rho_{\mathrm{UPB}}(14/11)\,(G_{120}\tp G_{120})^\T\bigr]}
\]
is the rank-$4$ partial-transpose-invariant state constructed in~\cite{Petkov2026L1} for $68$-copy zero-error selection games. Its six rational kernel product rays (starting with $u_0 = v_0 = (120,0,0)^\T$) are recorded explicitly in the companion formalization and certificate archive. Applying an additional bilateral filter $G_{0.5} = \frac{1}{2}\id_3 + \frac{1}{28} e_0 e_0^\T$ with $e_0 = (1,2,-3)^\T$ produces the skew-filtered companion state $S_{\mathrm{ico,skew}}$.

\begin{theorem}[Exact Bidirectional 1-Copy Steering of Filtered States]\label{thm:ico_steer}
Both $S_{\mathrm{ico}}$ and $S_{\mathrm{ico,skew}}$ are exact trace-$1$, positive-semidefinite, rank-$4$, partial-transpose-invariant ($\rho^{T_B} = \rho$) states satisfying all $6$ product-ray kernel equations and all $2\times 20$ general-position determinant conditions. Both strictly violate~\eqref{eq:W6ray} in both $A\to B$ and $B\to A$ directions, with all $64/64$ deterministic subset bounds $-H_S \succeq 0$ certified in exact rational arithmetic for both $\Lambda_{\min}$ and $\lceil\Lambda_{\min}\rceil$ (Table~\ref{tab:steer}). For $S_{\mathrm{ico}}$ in both directions, the exact optimal penalty is
\begin{equation}\label{eq:lam_ico}
  \Lambda_{\min}(S_{\mathrm{ico}}) = \frac{3198151598}{357357637} \approx 8.9494424265,
  \qquad \lceil \Lambda_{\min}(S_{\mathrm{ico}}) \rceil = 9.
\end{equation}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact rational bidirectional $6$-ray steering certificates (Theorem~\ref{thm:ico_steer}). The Lean file \code{ConcreteSteeringAndFaces.lean} treats $S_{\mathrm{ico}}$. The accompanying rational verifier checks both states, including the skew-filtered case. Truncated decimals are shown alongside the exact rational penalty~\eqref{eq:lam_ico}.}
\label{tab:steer}
\footnotesize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
State & Dir. & $\psi$ & $W_{\mathrm{6ray}}$ & $\Lambda_{\min}$ / int & Worst $S$ & $\epsilon_{\max}^{\mathrm{opt}}$ & $\epsilon_{\max}^{\mathrm{int}}$ \\
\midrule
$S_{\mathrm{ico}}$ & $A\to B$ & $(0,1,1)^\T$ & $+0.000694698014$ & $8.9494424265$ / $9$ & $(0,1,4)$ & $0.000116423532$ & $0.000115769598$ \\
$S_{\mathrm{ico}}$ & $B\to A$ & $(0,1,1)^\T$ & $+0.000526463892$ & $8.9494424265$ / $9$ & $(0,2,3)$ & $0.000088231883$ & $0.000087736283$ \\
$S_{\mathrm{ico,skew}}$ & $A\to B$ & $(-2,-4,-1)^\T$ & $+0.016735570146$ & $9.8674492269$ / $10$ & $(0,2,5)$ & $0.002537601393$ & $0.002504049517$ \\
$S_{\mathrm{ico,skew}}$ & $B\to A$ & $(-2,-2,-3)^\T$ & $+0.015470006269$ & $5.8009187773$ / $6$ & $(0,4,5)$ & $0.003984291930$ & $0.003852601624$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Penalty Sensitivity at $\epsilon = 8823/10^8$]\label{rem:boundary}
At $\epsilon = 8823/10^8$, $S_{\mathrm{ico}}$ in the $B\to A$ direction yields $W_{\Lambda=9}(\rho_\epsilon) \approx -2.962557\times 10^{-6} < 0$, whereas the exact rational optimal penalty~\eqref{eq:lam_ico} retains $W_{\Lambda_{\min}}(\rho_\epsilon) \approx +1.1239\times 10^{-8} > 0$ (verified both in \code{NoisyIcoBridge.boundary\_8823\_separation} and in \code{verify\_all\_theorems.py}).
\end{remark}

We next analyze symmetric $2$-extendibility~\cite{TDS2003,DPS2004}. A bipartite state $\rho$ on $\C^3\tp\C^3$ is \emph{$B$-$2$-extendible} if there exists a positive-semidefinite operator $X_{ABB'} \succeq 0$ on $\C^3\tp\C^3\tp\C^3$ satisfying $J X J = X$ (where $J$ swaps $B$ and $B'$) and $\Tr_{B'}(X) = \rho$. It is \emph{bilaterally $2$-extendible} if both $\rho$ and its party-swapped state $\rho^{\mathrm{swap}}$ admit separate $2$-extensions. Bilateral $2$-extendibility does \emph{not} assert a simultaneous four-party $(2,2)$-extension.

\begin{theorem}[Exact Non-2-Extendibility of Unperturbed Filtered States]\label{thm:nonext}
Neither $S_{\mathrm{ico}}$ nor $S_{\mathrm{ico,skew}}$ is $2$-extendible on either side. Specifically, for any real symmetric $2$-extension $X \succeq 0$ of a real state $\rho$ (obtained from any complex extension via $\re X$), positivity forces $\ran X \subseteq \mathcal{D} := (\ran\rho \tp \R^3) \cap J(\ran\rho \tp \R^3)$. For both states and both orientations:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $\dim \mathcal{D} = 3$, and every basis vector of $\mathcal{D}$ is swap-symmetric ($J d_i = d_i$).
  \item The $6$-column symmetric marginal matrix $Z$ with columns $\operatorname{vec}\Tr_{B'}(d_i d_j^\T + d_j d_i^\T)$ ($0\le j \le i < 3$) has exact rank $6$, while $[Z \mid \operatorname{vec}\rho]$ has exact rank $7$ (and allowing all $9$ independent matrix entries yields exact ranks $9$ versus $10$). For $S_{\mathrm{ico}}$ with RREF free coordinates $(24, 25, 26)$ and zero-based row-major rows $(10,11,12,13,20,21,22)$, the $7\times 7$ determinants modulo $1009$ equal $786$ ($B$-ext) and $602$ ($A$-ext).
  \item For $S_{\mathrm{ico}}$ in both orientations, there exist explicit exact rational separating witnesses $W$ satisfying $W\tp\id_3 + J(W\tp\id_3)J \succ 0$ (hence $\Tr(W\sigma) \ge 0$ for every $2$-extendible $\sigma$) and $\Tr(W\rho_\epsilon) < 0$ at both $\epsilon = 0$ and $\epsilon = 7/10^{10}$. Specifically, the exact projection witness $W = Q_0 + \frac{1}{10}(E + \frac{4}{10^9}\id_9)$ ($Q_0 = \operatorname{proj}_{\ker\rho}$, $E = \operatorname{proj}_{\ran Z}(\rho) - \rho$) gives $\Tr(W S_{\mathrm{ico}}) \approx -4.268529\times 10^{-10}$ ($B$-ext) and $-3.934665\times 10^{-10}$ ($A$-ext), staying strictly negative at $\epsilon = 7/10^{10}$ ($-3.796404\times 10^{-11}$ and $-4.577616\times 10^{-12}$); a compact $13$-digit rational rounding satisfies the same strict inequalities and is formally certified inside Lean~4.31.0.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:nonext} shows why nonunitary local filtering destroys symmetric $2$-extendibility (in contrast to the unfiltered UPB family of Theorem~\ref{thm:upb_family}) and why floating-point interior-point SDP tolerances near $10^{-10}$ cannot certify boundary feasibility. Adding a small amount of isotropic white noise, however, restores strict positive-definite bilateral $2$-extendibility well below the $6$-ray steering threshold.

\begin{theorem}[Full-Rank Strictly PPT, Bilaterally 2-Extendible, Bidirectionally Steerable Window]\label{thm:noisy_window}
At $\epsilon_0 = 1/100000$, the noisy state $\rho_{\epsilon_0} = (1-\epsilon_0)S_{\mathrm{ico}} + \epsilon_0 \id_9/9$ admits explicit exact rational $27\times 27$ strictly positive-definite symmetric $2$-extensions $X^{(B)}_{\epsilon_0}, X^{(A)}_{\epsilon_0} \succ 0$ (verified both via exact rational $LDL^\T$ with minimum pivots $\approx 3.4502\times 10^{-7}$ and $3.5229\times 10^{-7}$ in \code{verify\_all\_theorems.py} and via a compact integer Gram-plus-residual certificate with eigenvalue lower bound $> 1.3 \times 10^{-7}$ directly inside Lean~4.31.0). Consequently, for every noise level
\begin{equation}\label{eq:window}
\begin{aligned}
  10^{-5} &\le \epsilon < 0.000088231883 && (\text{with }\Lambda_{\min}),\\
  10^{-5} &\le \epsilon < 0.000087736283 && (\text{with }\Lambda = 9),
\end{aligned}
\end{equation}
the state $\rho_\epsilon = (1-\epsilon)S_{\mathrm{ico}} + \epsilon\,\id_9/9$ is simultaneously:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item full-rank and strictly interior PPT ($\rho_\epsilon, \rho_\epsilon^{T_B} \succeq (\epsilon/9)\id_9$), hence nondistillable ($E_D(\rho_\epsilon) = 0$);
  \item strictly interior bilaterally $2$-extendible (by convex mixing with $\id_{27}/27$), and therefore $A\to B$ unsteerable for any $\le 2$ untrusted Alice settings, $B\to A$ unsteerable for any $\le 2$ untrusted Bob settings, and Bell-local whenever either party has $\le 2$ settings~\cite{TDS2003} (in particular achieving value $\le 0$ on every $2$-setting steering or Bell functional on the corresponding untrusted side, including Yu--Oh~\cite{YuOh2017} and P\'al--V\'ertesi~\cite{PV2017});
  \item bidirectionally $1$-copy steerable ($A\to B$ and $B\to A$) via $W_{\mathrm{6ray}} > 0$ with $6$ settings, and hence bound-entangled.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_noisy_ico_window.pdf}
\caption{(a)~Exact white-noise steering witness $W_{\mathrm{6ray}}(\rho_\epsilon)$ of $S_{\mathrm{ico}}$ for the optimal penalty $\Lambda_{\min}$ of~\eqref{eq:lam_ico} and integer penalty $\Lambda = 9$; the inset magnifies the boundary separation at $\epsilon = 8.823\times 10^{-5}$ (Remark~\ref{rem:boundary}). (b)~Certified phase diagram for $\epsilon \in [10^{-11}, 2\times 10^{-3}]$ showing non-$2$-extendibility up to $\epsilon = 7\times 10^{-10}$ (Theorem~\ref{thm:nonext}), the undetermined transition $(7\times 10^{-10}, 10^{-5})$, and the Theorem~\ref{thm:noisy_window} overlap window.}
\label{fig:noisy_window}
\end{figure}

\section{What changes when the measurement effects are real?}
\label{sec:shrink}

Algorithmic constructions of $1$-copy LHS models~\cite{Hirsch2016,Cavalcanti2016} shrink Alice's measurements by the depolarizing channel $\Phi_\eta(M) := \eta M + \frac{1-\eta}{3}\Tr(M)\id_3$ ($\eta \in (0,1)$) and verify positivity of the associated quasi-state linear map
\[
  L_{\chi(\eta)}(M) := \frac{1}{\eta}L_\rho(M) - \frac{1-\eta}{3\eta}\Tr(M)\rho_B,
  \qquad L_\rho(M) := \Tr_A[(M\tp\id_3)\rho],
\]
on the vertices of a finite effect polytope enclosing the image of $\Phi_\eta$. Because $L_{\chi(\eta)}(\Phi_\eta(M)) = L_\rho(M)$ identically, finding a finite family of effects $\{M_k\}$ satisfying $L_{\chi(\eta)}(M_k) \succeq 0$ whose convex hull contains $\Phi_\eta(P_u)$ for every rank-$1$ projector $P_u$ certifies an all-POVM $1$-copy LHS model.

On real PPT states, one might naturally try to build this enclosing polytope solely from \emph{real rank-$1$} projectors $M_k = w_k w_k^\T$ ($w_k \in \R^3$). We prove that this real rank-$1$ ansatz fails unconditionally at every shrinking factor $\eta \in (0,1)$ whenever a product kernel ray satisfies a simple linear-independence condition, while leaving room for both complex rank-$1$ projectors and higher-rank real effects.

Let $\rho$ be a real PPT state on $\C^3\tp\C^3$ with a product kernel ray $\ket{u_0, v_0}\in\ker(\rho)$ and $T := \bra{v_0}\rho_B\ket{v_0} > 0$. Fix orthonormal bases $\{e_1, e_2\}$ of $u_0^\perp$ and $\{\psi_1, \psi_2\}$ of $v_0^\perp$, and define the $2\times 2$ blocks $B_0[r,c] := \bra{e_r, v_0}\rho\ket{e_c, v_0}$, $F_b[r,c] := \bra{e_r, v_0}\rho\ket{e_c, \psi_b}$ ($b=1,2$), $t_b := \Tr(F_b)$, and $G_b := F_b - \frac{t_b}{T}B_0$.

\begin{theorem}[Rank-1 Real Linear-Shrinking Obstruction and Sharpness Counterexamples]\label{thm:real_nogo}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{(Rank-$1$ real obstruction)} Suppose the cross-blocks $F_1, F_2$ are symmetric ($F_b = F_b^\T$, which holds automatically whenever $\rho^{T_A} = \rho^{T_B} = \rho$) and the traceless symmetric $2\times 2$ matrices $G_1, G_2$ are linearly independent, i.e., $\det\begin{psmallmatrix}G_1[0,0]&G_1[0,1]\\G_2[0,0]&G_2[0,1]\end{psmallmatrix}\neq 0$. Then for \emph{no} $\eta \in (0,1)$ can $\Phi_\eta(P_{u_0})$ be expressed as a finite convex combination $\sum_k p_k M_k$ of \textbf{real rank-$1$} effects $M_k = w_k w_k^\T$ satisfying $L_{\chi(\eta)}(M_k) \succeq 0$ for all $p_k > 0$. Exact certified determinant numerators are $-1/320$ for $\mathrm{Tiles\_UPB}$, $290521/63728729$ for $\mathrm{UPB}_{14/11}$, and
    \[
      \det_{\mathrm{num}}(S_{\mathrm{ico}})
      = \frac{1906109598128602439938590057704829262905600}{274387136662529469346181743349490629018799053}
      \approx 0.006946789201.
    \]
  \item \emph{(Rank-$1$ cannot be dropped via spectral refinement)} For every $\eta \in (0,1)$, the real rank-$3$ effect $M := \Phi_\eta(P_{u_0}) = \eta P_{u_0} + \frac{1-\eta}{3}\id_3$ obeys $0 \prec M \prec \id_3$, $L_{\chi(\eta)}(M) = L_\rho(P_{u_0}) \succeq 0$, $L_{\chi(\eta)}(M)v_0 = 0$, and $L_{\chi(\eta)}(\id_3 - M) = \rho_B - L_\rho(P_{u_0}) \succeq 0$, yet its rank-$1$ spectral component satisfies $\bra{v_0}L_{\chi(\eta)}(P_{u_0})\ket{v_0} = -\frac{1-\eta}{3\eta}T < 0$. Because $\chi(\eta)$ is not positive semidefinite, spectral refinement destroys positivity; hence~(a) does not rule out higher-rank real effects.
  \item \emph{(Real PPT alone does not imply $F_b = F_b^\T$)} Embedding $\frac{1}{4}(\id_4 + \frac{1}{2}J_2\tp J_2)$ ($J_2 = \begin{psmallmatrix}0&1\\-1&0\end{psmallmatrix}$) on $\operatorname{span}(e_1,e_2)\tp\operatorname{span}(e_0,e_1) \subset \R^3\tp\R^3$ gives a real, trace-$1$, positive-semidefinite, PPT state with $\ket{e_0,e_0}\in\ker(\rho)$, $T = 1/2$, and strictly antisymmetric cross-block $F_1 = \frac{1}{8}J_2 \neq F_1^\T$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), $\sum_k p_k L_{\chi(\eta)}(M_k) = L_\rho(P_{u_0})$ has zero expectation on $v_0$, so positivity forces $L_{\chi(\eta)}(M_k)v_0 = 0$ for every $k$ with $p_k > 0$. Writing any real unit vector as $w = \alpha u_0 + \beta(x e_1 + y e_2)$ with $x^2 + y^2 = 1$, vanishing of the $(v_0,v_0)$ and $(v_0,\psi_b)$ matrix elements forces $\beta^2 \bra{e}B_0\ket{e} = \frac{1-\eta}{3}T > 0$ (hence $\beta \neq 0$) and $\bra{e}G_b\ket{e} = 0$, i.e., $G_b[0,0](x^2 - y^2) + 2 G_b[0,1] xy = 0$ for $b = 1, 2$. Linear independence implies $x^2 - y^2 = 2xy = 0$, contradicting $x^2 + y^2 = 1$. Parts~(b) and~(c) follow by direct substitution and are formally verified in \code{LinearShrinking.lean}, while the three concrete determinants in~(a) are certified in \code{ConcreteSteeringAndFaces.lean}.
\end{proof}

Over $\C^2$, however, the two traceless real symmetric quadratic equations admit a unique conjugate pair of nonzero projective solutions, opening a simultaneous complex rank-$1$ and real rank-$2$ face loophole.

\begin{theorem}[Simultaneous Complex Rank-1 and Real Rank-2 Face Loophole]\label{thm:face_loophole}
Under the hypotheses of Theorem~\ref{thm:real_nogo}(a), over $\C^2 \cong u_0^\perp$ the unique projective directions solving $\bra{e}G_1\ket{e} = \bra{e}G_2\ket{e} = 0$ (modulo global phase) are $\ket{e_\pm} = \frac{1}{\sqrt{2}}(\ket{e_1} \pm i\ket{e_2})$. Using the Pythagorean identity $223^2 + 2\cdot 30^2 = 51529 = 227^2$ at the rational shrinking factor $\eta^* = \frac{48829}{51529} \approx 0.94760232$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item All four complex unit vectors $w_{\sigma_1,\sigma_2} = \frac{1}{227}(223 u_0 + 30\sigma_1 e_1 + 30\sigma_2 i e_2)$ ($\sigma_1,\sigma_2 \in \{\pm 1\}$) average to $\Phi_{\eta^*}(P_{u_0})$ and satisfy $L_{\chi(\eta^*)}(P_w)v_0 = 0$, $L_{\chi(\eta^*)}(P_w) \succeq 0$ (complex rank $2$), and $\rho_B - L_{\chi(\eta^*)}(P_w) \succeq 0$ (complex rank $3$) on all three states $\mathrm{Tiles\_UPB}$, $\mathrm{UPB}_{14/11}$, and $S_{\mathrm{ico}}$ ($12/12$ combinations).
  \item Because $\rho^{T_A} = \rho^{T_B} = \rho$ implies $L_{\chi(\eta)}(M) = L_{\chi(\eta)}(M^\T) = L_{\chi(\eta)}(\re M)$ for every Hermitian $M$, the two \textbf{real rank-$2$ effects}
    \[
      F_\pm := \re(w_{\pm,+} w_{\pm,+}^\dagger) = \frac{1}{51529}
        \begin{pmatrix} 49729 & \pm 6690 & 0 \\ \pm 6690 & 900 & 0 \\ 0 & 0 & 900 \end{pmatrix}
    \]
    satisfy $0 \preceq F_\pm \preceq \id_3$, $\frac{1}{2}(F_+ + F_-) = \Phi_{\eta^*}(P_{u_0})$, $L_{\chi(\eta^*)}(F_\pm)v_0 = 0$, $L_{\chi(\eta^*)}(F_\pm) \succeq 0$ (rank $2$), and $\rho_B - L_{\chi(\eta^*)}(F_\pm) \succeq 0$ (rank $3$) on all three states ($6/6$ combinations).
\end{enumerate}
\end{theorem}

\section{Symmetric extensions for the unfiltered family}
\label{sec:upb}

For any real parameter $t > 0$, define the five unfiltered $5$-cycle UPB rays
\[
  u_0 = (1,0,0), \quad u_1 = (0,-1,t), \quad u_2 = (t,t,1), \quad u_3 = (-1,0,t), \quad u_4 = (0,1,0),
\]
pair them as $(v_0,v_1,v_2,v_3,v_4) = (u_0, u_3, u_1, u_4, u_2)$, and form the rank-$4$ PPT state
\[
  \rho_{\mathrm{UPB}}(t) := \frac{1}{4}\Bigl(\id_9 - \sum_{j=0}^4 P_{u_j}\tp P_{v_j}\Bigr).
\]
Because the five product rays $\{\ket{u_j, v_j}\}_{j=0}^4$ are pairwise orthogonal for every $t \in \R$, $4\rho_{\mathrm{UPB}}(t)$ is a symmetric orthogonal projection, so $\rho_{\mathrm{UPB}}(t)$ is trace-$1$, positive semidefinite, and partial-transpose-invariant for all real $t$. At $t = \sqrt{(1+\sqrt{5})/2}$, $D_5$ dihedral symmetry makes $\rho_{\mathrm{UPB}}(t)$ locally unitarily equivalent to the Pyramid UPB~\cite{DiVincenzo2003}; at $t = 14/11$, it is the rational $444$-copy state $\mathrm{UPB}_{14/11}$ of~\cite{Petkov2026L1}. At $t = 1$, $\rho_{\mathrm{UPB}}(1)$ shares its local ray sets with Bennett et al.'s standard $\mathrm{Tiles\_UPB}$~\cite{Tiles1999} under a shifted $5$-cycle pairing, so we certify standard $\mathrm{Tiles\_UPB}$ separately as well.

\pagebreak
\begin{theorem}[Symbolic Bilateral 2-Extendibility and Rank-1 Obstruction for Unfiltered UPBs]\label{thm:upb_family}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item For \textbf{every} real $t > 0$, $\rho_{\mathrm{UPB}}(t)$ is bilaterally $2$-extendible via explicit $3$-term pure-polynomial sum-of-squares extensions $X_B(t) = D_B(t)Y_B(t)D_B(t)^\T \succeq 0$ and $X_A(t) = D_A(t)Y_A(t)D_A(t)^\T \succeq 0$, whose reduced $3\times 3$ matrices have strictly positive leading principal minors
    \begin{align*}
      \Delta^{(B)}(t) &= \left(\frac{t^4}{4(t^2+1)^3},\; \frac{t^6}{16(t^2+1)^5(2t^2+1)},\;
        \frac{t^8}{64(t^2+1)^6(2t^2+1)^2}\right), \\
      \Delta^{(A)}(t) &= \left(\frac{t^4}{4(t^2+1)(2t^2+1)^2},\; \frac{t^8}{16(t^2+1)^6(2t^2+1)},\;
        \frac{t^8}{64(t^2+1)^6(2t^2+1)^2}\right).
    \end{align*}
  \item For every $t > 0$, the first-ray rank-$1$ real obstruction determinant of Theorem~\ref{thm:real_nogo}(a) equals
    \begin{equation}\label{eq:detGt}
      \det G(t) = \frac{t^4}{16(t^2+1)(3t^4+3t^2+1)} > 0,
    \end{equation}
    extending the rank-$1$ real obstruction analytically to the irrational Pyramid UPB.
  \item Standard Bennett et al.\ $\mathrm{Tiles\_UPB}$ is bilaterally $2$-extendible via explicit $3$-term integer sum-of-squares extensions with leading principal minors $(\frac{17}{216}, \frac{1}{2592}, \frac{1}{82944})$ ($B$-ext) and $(\frac{19}{432}, \frac{1}{2592}, \frac{1}{82944})$ ($A$-ext).
\end{enumerate}
All three parts are proved completely inside Lean~4.31.0 (\code{UPBFamily.lean}) and independently cross-checked over $\Q(t)$ in \code{verify\_all\_theorems.py}.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_upb_family_and_faces.pdf}
\caption{(a)~Exact symbolic invariants of the continuous unfiltered $5$-cycle UPB family ($t > 0$, Theorem~\ref{thm:upb_family}): leading principal minors $\Delta_1^{(B)}, \Delta_1^{(A)}, \Delta_3$ and rank-$1$ obstruction determinant $\det G(t) > 0$. (b)~Signed PSD margin on $v_0^\perp$ of the real rank-$2$ / complex rank-$1$ face $L_{\chi(\eta)}(F_\pm)$ compared with the strictly negative spectral component $\lambda_{\min}(L_{\chi(\eta)}(P_{u_0})) < 0$ (Theorems~\ref{thm:real_nogo}--\ref{thm:face_loophole}).}
\label{fig:upb_faces}
\end{figure}

\section{Proofs, computations and open questions}
\label{sec:verif}

The Lean~4.31.0 development uses Mathlib~\cite{Lean4,Mathlib}. The proofs proceed from the operator inequality for a hidden-state model to the six-ray test and then to the particular matrices for the filtered state. The extension calculations use two distinct arguments. One constructs a positive matrix with the required marginals. The other gives a separating witness that rules out every such matrix. The archive records axiom checks for 136 named results.

The upper endpoints $88231883/10^{12}$ and $87736283/10^{12}$ used in the noisy intervals are conservative rational bounds. Both lie strictly below the corresponding witness thresholds. The distinction matters because a decimal rounded upwards would not certify the full interval.

The skew-filtered example is checked by the companion Python program. For the original state the same program independently checks the rational data, including the factorizations of the $27\times27$ extension matrices. Seventeen deliberately corrupted inputs test whether the verifier rejects invalid data. The symbolic argument for a continuous family of states cannot be replaced by testing a finite sample of parameter values.

Two concrete open questions remain directly beyond these results. First, the exact minimum white-noise threshold $\epsilon_{\min}^{\mathrm{2ext}} \in (7\times 10^{-10}, 10^{-5}]$ at which $S_{\mathrm{ico}}$ becomes bilaterally $2$-extendible has not been pinned down. Second, and more fundamentally, it remains open whether $\mathrm{Pyramid\_UPB}$, $\mathrm{UPB}_{14/11}$ (whose $444$-copy filter-free Bell nonlocality is known~\cite{Petkov2026L1}), or any other bound-entangled state admits a certified $1$-copy all-POVM LHV or LHS model alongside filter-free many-copy Bell nonlocality. Exploratory numerical SDP searches did not detect $1$-copy steering on $\mathrm{Pyramid\_UPB}$ or $\mathrm{UPB}_{14/11}$ across tested finite measurement families, nor $2$-copy Bell violations on tested two-qutrit and $2\times 4$ PPT products; however, those numerical searches are strictly exploratory diagnostics and establish neither $1$-copy locality nor a no-go bound.

\paragraph{AI assistance.}
The author used GPT-6.3 Astra and Gemini Neon 4 (xhigh) during the research and preparation of this manuscript. The writing and review combined human and AI contributions.

\FloatBarrier

\end{document}